\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,mathrsfs,microtype}
\usepackage[margin=1.13in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdfauthor={Yan-cheng Lin},pdfdisplaydoctitle=true,pdftitle={Common colourings of two matroids when one is paving}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\title[Common colourings with a paving matroid]{Common colourings of two matroids when one is paving}
\author{Yan-cheng Lin}
\address{Anhui University of Chinese Medicine, China (present affiliation)}
\email{lin522026298@outlook.com}
\urladdr{https://orcid.org/0009-0000-8474-1268}
\date{December 13, 2026}
\begin{document}
\begin{abstract}
Let \(M,N\) be matroids on the same finite set, with \(M\) paving.
If each matroid can be coloured with \(m\ge3\) colours, then there is a common \(m\)-colouring. The colour classes can be chosen to
differ in size by at most one. The bound three is sharp. The proof
starts with a partition into bases of \(N\) having as few dependent
parts in \(M\) as possible. If one defective part persists, symmetric
exchanges with a second part force a unique pairing. A third part
leads to incompatible pairings.
\end{abstract}
\maketitle

\section{Introduction}
A colouring of a matroid is a partition of its ground set into
independent sets. If two matroids live on the same set, one may ask
how many colours are needed to make every colour class independent
in both. For a pair of partition matroids this is bipartite edge
colouring. More generally, Davies and McDiarmid~\cite{DM} proved that
the larger of the two individual colouring numbers suffices for
strongly base-orderable matroids. See B\'erczi and Schwarcz~\cite{BS}
for extensions of this theorem, and Berger and Guo~\cite{BG} for
bounds without exchange hypotheses.

Recall that a rank \(r\) matroid is \emph{paving} if every set of
fewer than \(r\) elements is independent.

\begin{theorem}\label{main}
Let \(M,N\) be finite matroids on \(E\), with \(M\) paving. Let
\(m\ge3\). If \(E\) is the union of \(m\) independent sets in each
of \(M,N\), then \(E\) has a partition into \(m\) common independent
sets of sizes \(\lfloor |E|/m\rfloor\) or \(\lceil |E|/m\rceil\).
Empty parts are allowed.
\end{theorem}

For \(m=2\) take the cycle matroid of \(K_4\) and the partition
matroid allowing at most one edge from each pair of opposite edges.
Each admits a partition into two bases. A spanning tree meeting each
pair is a star, and its complement is a triangle. Thus there is no
common two-colouring. This example, also used in the study of rainbow
trees~\cite{HKL}, shows why a third colour matters.

Taking \(N\) to be the partition matroid with capacity one on each
of \(r\) disjoint input bases of \(M\) gives the paving case of Rota's
basis conjecture for \(r\ge3\). Geelen and Humphries~\cite{GH}
proved a more flexible transversal theorem in which the paving
matroid can vary with the output part. Here a single paving matroid
is paired with an arbitrary second matroid. Paving is required on
the ground set on which the colouring is sought.

\section{Reduction to partitions into bases}

It suffices to treat matroids of the same rank \(r\) on \(mr\)
elements, each separately partitionable into \(m\) bases.
Indeed, delete repeated memberships in the two given covers to
obtain partitions. Make each partition equitable by repeatedly
transferring an element from a largest to a smallest part if their
sizes differ by at least two. Augmentation permits this transfer
and the sum of squared sizes decreases.

Suppose \(E\ne\varnothing\), set \(r=\lceil |E|/m\rceil\) and
truncate both matroids to rank \(r\). Both partitions survive and
the first matroid remains paving. Let \(D\) be a set of \(mr-|E|\)
new elements. Add these elements freely at rank \(r\) to the first
matroid, one at a time. Each new element extends every independent
set of size less than \(r\), so paving is preserved. On the second
side take the direct sum with the uniform matroid of capacity one
on \(D\), then truncate to rank \(r\). If \(D\) is empty these
operations are unnecessary. In each partition put one new element
into each short part. This gives the required pair of base partitions.
Any common base partition of the new ground set has at most one
new element per part. Removing them proves the size assertion.

The empty ground set and rank one are immediate. In rank two make
a bipartite multigraph whose two vertex classes are the parallel
classes of \(M\) and of \(N\), with one edge per element. There are
no loops in either matroid, and the maximum degree is at most \(m\).
By K\H{o}nig's edge colouring theorem the edges split into \(m\)
matchings. If two matchings differ in size by at least two, interchange
their colours on an alternating path with one more edge in the larger
matching. Repeating gives size two throughout.

\section{A pair of parts with forced exchanges}

Assume henceforth that \(r\ge3\), and suppose for a contradiction
that there is no common base partition. All partitions used below
are into bases of \(N\). A part is \emph{good} if it is also a basis
of \(M\), and \emph{bad} otherwise. All closures and hyperplanes
below refer to \(M\). A swap of \(x\in X\) with \(y\in Y\) is
\emph{allowed} if both parts remain bases of \(N\). Every element
in either part has an allowed partner in the other by symmetric
basis exchange~\cite{Oxley}.

Every bad part spans a hyperplane, and every \(r-1\) of its elements
span that same hyperplane. Two distinct hyperplanes meet in at most
\(r-2\) elements, because any \(r-1\) elements are independent.
In particular, if \(A\) is bad in \(H\) and \(B\) has exactly two
elements outside \(H\), swapping either of these with an allowed
partner in \(A\) makes both parts good. Each then has \(r-1\)
elements of \(H\) and one outside.

\begin{lemma}\label{one}
There is a partition with just one bad part \(A\), and a good
part \(B\) disjoint from \(H=\operatorname{cl}(A)\).
\end{lemma}
\begin{proof}
Minimize the number of bad parts. If two of them span different
hyperplanes, swap an element of the second outside the first
hyperplane with a partner in the first part. This makes the first
part good. Thus all bad parts span the same \(H\).

The separate partition into bases of \(M\) gives at least \(m\)
elements outside \(H\). If two or more parts are bad, some good
part contains at least two such elements. Swap one into a bad part.
If the donor becomes bad, its hyperplane differs from \(H\), since
it still has an element outside \(H\). Another bad part in \(H\)
remains, and the preceding argument applies. This contradicts
minimality in either case.

Over all partitions with a unique bad part \(A\) and all choices
of a second part \(B\), maximize \(q=|B\setminus H|\). The outside
count gives \(q\ge2\), and the two-element observation excludes
\(q=2\). For each \(b\in B\setminus H\) choose an allowed partner
\(a_b\in A\). The new part \(A_b=A-a_b+b\) is good. Hence
\(B_b=B-b+a_b\) must be bad in
\[
 K_b=\operatorname{cl}(B-b).
\]
In particular \(a_b\in K_b\) and \(b\notin K_b\). For distinct
\(b,b'\) the two hyperplanes are distinct and intersect in precisely
\(B\setminus\{b,b'\}\). Their portions outside \(B\) are disjoint.

Fix a third part \(C\). Maximality of \(q\), applied after the swap,
gives \(|C\cap K_b|\ge r-q\) for each \(b\), whence
\(q(r-q)\le r\). If \(3\le q\le r-2\), then \(r\ge5\) and
\(q(r-q)\ge2(r-2)>r\). If \(q=r-1\), maximality also implies
\(A_b\cap K_b\ne\varnothing\). Since \(b\notin K_b\), this supplies
a second element of \(A\cap K_b\) besides \(a_b\). The disjoint
sets \(A\cap K_b\) would contain at least \(2(r-1)>r\) elements.
Thus \(q=r\).
\end{proof}

Call \((A,B)\) a \emph{separated pair} if \(A\) is the unique bad
part and \(B\) misses its hyperplane.
\begin{lemma}\label{matching}
For every separated pair the allowed swaps between its two parts
form a perfect matching. Each swap produces a separated pair with
the roles of the parts reversed.
\end{lemma}
\begin{proof}
For all \(r\) choices of \(b\), the disjoint sets \(A\cap K_b\)
above are nonempty, hence singletons. Every allowed partner of \(b\)
must be in \(K_b\), or both parts would become good. The new good
part \(A_b\) loses its unique element in \(K_b\) and gains \(b\)
outside \(K_b\).
\end{proof}

\section{The third part in rank at least four}

Fix a separated pair \((A,B)\) and a third part \(C\). Set
\(D=A\cup B\). For \(c\in C\) define
\[
 L_c=\operatorname{cl}(C-c),\qquad T_c=D\cap L_c .
\]
The \(T_c\) are pairwise disjoint, by the intersection calculation
in Lemma~\ref{one}. Keep \(C\) fixed and consider all partitions
of \(D\) reachable by allowed swaps between its two parts.
Lemma~\ref{matching} applies after every step. Call a part that
occurs in any of these partitions a reachable part. Each reachable
part has \(r\) neighbours obtained by one swap, of the opposite
goodness, and the swaps pair its elements bijectively with the
elements of its complement in \(D\).

\begin{lemma}\label{third}
If \(r\ge4\), each \(T_c\) has size two and each reachable part
meets it in one element. Every allowed swap within a reachable
partition exchanges the two members of one \(T_c\).
\end{lemma}
\begin{proof}
If a reachable bad part \(X\) misses \(T_c\), then
\(c\in\operatorname{cl}(X)\). Otherwise a swap of \(c\) with a
partner in \(X\) makes \(X\) good, and \(C\) too remains good since
the partner lies outside \(L_c\).

Fix a reachable good part \(Y\). At most one of its bad neighbours
can miss \(T_c\). Indeed, two such neighbours share \(r-2\) elements
of \(Y\), and their hyperplanes both contain \(c\). These hyperplanes
are distinct since their union of generating sets contains \(Y\).
This contradicts the bound on their intersection.

If \(|T_c|\le2\) and \(Y\) misses \(T_c\), at most two swaps from
\(Y\) can insert a member of \(T_c\). At least two bad neighbours
would miss it. Thus every reachable good part meets every \(T_c\)
of size at most two. In particular no \(T_c\) is empty. If
\(T_c=\{x\}\), start with a good part, make a swap avoiding \(x\),
then from the resulting bad part make the swap removing \(x\).
This yields a good part missing \(x\), again impossible.

The \(r\) disjoint sets \(T_c\) in \(D\) therefore all have size
two. A reachable bad part missing one of them could insert a member
by at most two of its \(r\) swaps, although every good neighbour must
meet that set. Thus all parts meet all \(r\) sets and do so exactly
once. A swap preserving these counts exchanges members of a single
set.
\end{proof}

We now change the role of the third part. For any reachable bad
\(X\), choose \(c\in C\setminus\operatorname{cl}(X)\). Its allowed
partner \(x\in X\) must lie in \(T_c\), since the new \(C-c+x\)
must be bad. As \(x\) is unique in \(X\cap L_c\), the new good
part \(X-x+c\) misses \(L_c\). Apply Lemma~\ref{matching} to the
inverse exchange. It shows that \(C\) was disjoint from
\(\operatorname{cl}(X)\). In particular \(C\) misses every \(K_b\)
arising by one swap from \(A,B\).

Choose any \(c\in C\) and exchange it with an allowed \(a\in A\).
The resulting parts form a separated pair by the same argument.
Now keep \(B\) fixed as the third part. Lemma~\ref{third} says that
the inverse exchange of \(a,c\) takes place within one set
\((A\cup C)\cap K_b\). This is impossible since \(C\) misses all
\(K_b\).

\section{Rank three}

Let \((A,B)\) again be any separated pair, and \(C\) a third part.
We first exclude the case in which \(C\) has a single element \(c_0\)
outside \(H=\operatorname{cl}(A)\). Write \(C=\{c_0,c_1,c_2\}\).
Each line \(K_b\) meets \(H\) exactly in \(a_b\), so contains neither
\(c_1\) nor \(c_2\). If \(c_0\in K_b\), the part \(C\) has exactly
two elements outside \(K_b\) and can repair \(B_b\). Hence \(C\)
misses every \(K_b\).

For each \(b\) the pair \((B_b,C)\) is now separated. The unique
partner of \(c_0\) lies in \(\operatorname{cl}(C-c_0)=H\), so it
is \(a_b\). The two elements of \(B-b\) must then lie one each on
the two lines \(L_{c_1},L_{c_2}\), which are disjoint outside \(C\).
This would split each of the three pairs from \(B\) between the
same two disjoint sets, an impossibility.

Since \(C\) is good, and two elements outside \(H\) would allow a
repair, \(C\) must miss \(H\). This conclusion applies to every
separated pair and third part. Applying it to \((B_b,A_b)\) shows
that \(C\) misses every \(K_b\). Interchanging \(B,C\) in the
argument gives \(B\cap L_c=\varnothing\) for every \(c\). But in
the separated pair \((B_b,C)\), either element of \(B-b\) must
have a partner \(c\) in \(C\) and hence belong to \(L_c\).
This last contradiction completes the proof of Theorem~\ref{main}.

\par\medskip\begingroup\hyphenpenalty=10000\noindent\textbf{AI assistance.} GPT-series agents (OpenAI Codex) provided assistance. The author is responsible for the manuscript and accompanying code.\par\endgroup

\end{document}